\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.12in,vmargin=1.04in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A Negative Answer to the Generalized Andrews-Curtis Conjecture},pdfauthor={Sayed Barez},
 pdfsubject={Andrews-Curtis equivalence of normally generating tuples},
 pdfkeywords={perfect groups, normal generation, Andrews-Curtis moves, linking numbers}}
\newtheorem{theorem}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}
\newtheorem{cor}[prop]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\SU}{\mathrm{SU}(2)}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\HH}{\mathbb H}
\newcommand{\RP}{\mathbb{RP}}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\Ad}{Ad}

\DeclareMathOperator{\divis}{div}
\allowdisplaybreaks[1]
\title{\LARGE A Negative Answer to the Generalized\\[3pt] Andrews--Curtis Conjecture}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle

\begin{abstract}
For each pair of integers $r\geq 1$ and $n\geq\max\{2,r\}$, we construct a finitely presented perfect group of weight $r$ with infinitely many Andrews--Curtis classes of normally generating $n$-tuples. All these tuples have the same image in the abelianization. This gives a negative answer to the generalized Andrews--Curtis conjecture of Borovik, Lubotzky and Myasnikov. We also obtain finitely generated residually finite examples. The invariant is the divisibility of a homology class in the complement of the central tuples in $\mathrm{SU}(2)^n$. A single commutator identity ensures normal generation as the divisibility ranges over all positive integers.
\end{abstract}

\section{Introduction}

Let $G$ be a finitely generated group. Its \emph{weight} $w(G)$ is the least number of
elements whose normal closure is $G$. Write $\mathcal N_n(G)$ for the set of normally
generating $n$-tuples. Two such tuples are \emph{Andrews--Curtis equivalent} if they are
related by a finite sequence of the moves listed below and their inverses.
\begin{enumerate}
\item permute the entries or invert an entry,
\item multiply one entry on either side by a different entry,
\item conjugate an entry by an arbitrary element of $G$.
\end{enumerate}
We write $\sim_{\rm AC}$ for this equivalence relation. Every homomorphism preserves a
sequence of moves, so equivalence descends to the abelianization $G_{\rm ab}=G/[G,G]$.

Borovik, Lubotzky and Myasnikov \cite[p.~4]{BLM} asked for a group in which the converse
fails. In the formulation called GACC~1 by Guyot \cite[p.~3]{Guyot}, the question is whether
the natural map
\[
 \mathcal N_n(G)/{\sim_{\rm AC}}\longrightarrow
 \mathcal N_n(G_{\rm ab})/{\sim_{\rm AC}}
\]
is injective for every $n\geq\max\{2,w(G)\}$. Borovik, Lubotzky and Myasnikov proved the
finite-group result \cite[Theorem~1.1]{BLM}, and Guyot proved GACC~1 for soluble groups
\cite[Theorem~1.3]{Guyot}.

\begin{theorem}\label{thm:main}
Let $r\geq 1$ and $n\geq\max\{2,r\}$. There exists a finitely presented perfect group $G$ of
weight $r$ and a sequence
\[
                     U_1,U_2,\ldots\in\mathcal N_n(G)
\]
of pairwise Andrews--Curtis inequivalent tuples. The group has a finitely generated
residually finite quotient of weight $r$ in which the images of the tuples remain pairwise
inequivalent.
\end{theorem}

For a perfect group the target of the displayed map is a singleton. Theorem~\ref{thm:main}
therefore gives a negative answer for every admissible pair $(r,n)$, including arbitrarily
large excess $n-r$. The group is fixed as the tuple varies. In every finite quotient all these classes coalesce
(Corollary~\ref{cor:finite}).

\paragraph{The invariant.}
Identify $K=\SU$ with the unit quaternions. A family of representations parametrized by a
closed oriented $(3n-1)$-manifold sends a tuple to a cycle in $K^n$. When this cycle misses the
central tuples, it determines linking numbers around the missing points, up to a common
additive constant. The greatest common divisor of their differences is invariant under the
moves. The main issue is conjugation, since the conjugating element can vary over the
parameter manifold.

\paragraph{The construction.}
We first arrange that the invariant equals $j$ on the tuple
\[
                 (a_1,\ldots,a_{n-1},bt^j).
\]
The last entry has a commutator independent of $j$. This lets us force all the tuples to
normally generate by a single relation. We realize the necessary function identities in a
finite presentation of weight one, then prescribe the weight by taking a direct product. The
final section explains why substitution of a normally generating tuple in a free group
preserves the invariant.

\section{Linking about the central tuples}

Throughout, $n\geq2$, $d=3n-1$, and
\[
       X=K^n,\qquad Z=\{1,-1\}^n,\qquad N=X\setminus Z.
\]
Orient $X$ by the product orientation. All homology groups have integral coefficients. At
each $c\in Z$ let $\ell_c$ denote the homology class of the oriented boundary of a small ball
about $c$.

\begin{lem}\label{lem:lattice}
The linking spheres give an isomorphism
\[
  H_d(N)\cong\left(\bigoplus_{c\in Z}\Z\ell_c\right)
     \bigg/\Z\left(\sum_{c\in Z}\ell_c\right).
\]
Moreover, $H_{d-3}(N)=0$.
\end{lem}
\begin{proof}
Excision identifies $H_{d+1}(X,N)$ with $\Z^{Z}$ using the local orientations, and all other
relative groups vanish. Since $K$ is a $3$-sphere, $X$ has homology only in degrees divisible
by three. The exact sequence of the pair contains
\[
 H_{d+1}(X)\longrightarrow H_{d+1}(X,N)
 \xrightarrow{\partial} H_d(N)\longrightarrow H_d(X)=0.
\]
The first arrow sends $[X]$ to the constant vector of ones, and $\partial$ sends each
coordinate vector to the corresponding linking sphere. In degrees below $d$ the inclusion
$N\to X$ induces isomorphisms on homology. The positive degree $d-3=3n-4$ is congruent to two
modulo three.
\end{proof}

For a class $\lambda$ in a free abelian group let $\divis(\lambda)$ be the greatest common
divisor of its coordinates in any integral basis, with $\divis(0)=0$. In the lattice of
Lemma~\ref{lem:lattice} a lift $(m_c)$ gives
\begin{equation}\label{eq:div}
 \divis(\lambda)=\gcd\{m_c-m_{c'}:c,c'\in Z\}.
\end{equation}
Indeed, subtracting one fixed coordinate from all the others gives integral coordinates on
the quotient.

Let $S$ be a closed connected oriented $d$-manifold and let $\rho:G\to C(S,K)$ be a
homomorphism, where the function group uses pointwise multiplication. For
$U=(g_1,\ldots,g_n)$ define
\[
 f_U(s)=(\rho(g_1)(s),\ldots,\rho(g_n)(s)).
\]
Whenever $f_U(S)\subseteq N$, put $I_\rho(U)=\divis((f_U)_*[S])$.

\begin{prop}\label{prop:move}
If $I_\rho(U)$ is defined and $U\sim_{\rm AC}V$, then $I_\rho(V)$ is defined and equals $I_\rho(U)$.
\end{prop}
\begin{proof}
At each point all the moves and their inverses preserve the set of central tuples.
Permutation, inversion and multiplication of entries are fixed diffeomorphisms of $N$. The
induced integral automorphisms preserve divisibility.

For conjugation in coordinate $i$ use the full action
\[
 A_i:K\times N\longrightarrow N,\qquad
 (k,x)\longmapsto(x_1,\ldots,kx_i k^{-1},\ldots,x_n).
\]
By the K\"unneth formula and Lemma~\ref{lem:lattice},
\[
 H_d(K\times N)\cong H_d(N)\oplus H_{d-3}(N)=H_d(N).
\]
Thus the section $x\mapsto(1,x)$ induces an isomorphism on $H_d$. The action and the second
projection agree on this section, so they induce the same homomorphism on $H_d$. Apply this
equality to the image of $[S]$ under $(\rho(g),f_U)$ for the conjugating element $g$. Even
the full homology class is unchanged by this move.
\end{proof}

\section{Tuples of arbitrary divisibility}\label{sec:tuples}

Write $\mathfrak k=\operatorname{Im}\HH$. Let $D$ be the closed unit ball of the oriented vector space
\[
       \mathfrak k^{\,n-1}\oplus\operatorname{span}_{\R}(\mathbf j,\mathbf k),
       \qquad S=\partial D\times S^1.
\]
Orient $S$ as the boundary of $D\times S^1$. Use coordinates $z=(z_1,\ldots,z_n)$ on $D$ and
$\theta\in\R/2\pi\Z$ on the circle. Fix $0<\eta<1/4$ and define
\[
 a_i(z)=\exp(\eta z_i)\quad(i<n),\qquad
 b(z)=\exp(\eta z_n),\qquad t(\theta)=\exp(\mathbf i\theta).
\]
We use the same letters for their restrictions to $S$. For $j\geq1$ consider the tuple of functions
\begin{equation}\label{eq:tuple}
                  U_j=(a_1,\ldots,a_{n-1},bt^j).
\end{equation}

\begin{prop}\label{prop:link}
The map $f_j:S\to X$ given by $U_j$ avoids $Z$ and satisfies
$\divis((f_j)_*[S])=j$ in $H_d(N)$.
\end{prop}
\begin{proof}
If the first $n-1$ entries are central then $z_i=0$ for $i<n$. If $bt^j$ is also central then
$b$ lies on the $\mathbf i$-circle. Its imaginary part lies in
$\operatorname{span}_{\R}(\mathbf j,\mathbf k)$, so $b=1$ and $z_n=0$. This contradicts
$z\in\partial D$.

For $j=1$ the same formulas extend over $D\times S^1$ and meet $Z$ exactly at $(0,0)$ and
$(0,\pi)$. Their images are the two points $(1,\ldots,1,\pm1)$. In translated tangent
coordinates the first $n-1$ derivative blocks are $\eta$ times the identity. The last block
sends $(w,s)$ to $\eta w+s\mathbf i$. Both derivatives are invertible. The relative
fundamental class therefore maps in $H_{d+1}(X,N)$ to a vector with two entries of absolute
value one and all other entries zero. Its boundary is $(f_1)_*[S]$. At least one puncture is
unused since $2^n>2$, so \eqref{eq:div} gives divisibility one.

Finally $f_j$ is $f_1$ precomposed with the degree $j$ covering
$(z,\theta)\mapsto(z,j\theta)$ of $S$. Hence $(f_j)_*[S]=j(f_1)_*[S]$.
\end{proof}

Use the commutator convention $[x,y]=xyx^{-1}y^{-1}$ and put $p=\mathbf i$. Conjugation by
$p$ reverses the $\mathbf j,\mathbf k$ plane and fixes $t$. Thus
\begin{equation}\label{eq:comm}
               [bt^j,p]=[b,p]=b^2\qquad(j\geq1).
\end{equation}
The tuple $U_*=(a_1,\ldots,a_{n-1},[b,p])$ misses $Z$, since $2\eta<\pi$ and the $z_i$ cannot
all vanish on $\partial D$. We will impose the relation $[t,p]=1$ explicitly. It then
suffices to force normal generation by $U_*$, independently of $j$.

\section{Finite relations in groups of sections}\label{sec:relations}

We need a way to turn continuous functions into finitely many generators while controlling
their normal closure. We give the construction for quaternion bundles, since the argument for
prescribed weight will use a nontrivial bundle.

Let $B$ be a compact smooth manifold, $E\to B$ an oriented Euclidean $3$-plane bundle and
$\mathcal S$ the group of continuous unit sections of $\R\oplus E$. In each oriented
orthonormal frame use quaternion multiplication. Frame changes preserve the inner product and
cross product, so the group law is well defined. We call $\exp f$ an \emph{exponential
section} for $f$ a continuous section of $E$.

Fix the following elements in a single fiber.
\[
 c=\frac{\cos(\pi/5)}{\sin(\pi/3)},\quad
 v=-c\mathbf i+\sqrt{1-c^2}\mathbf j,\quad
 p=\mathbf i,\quad q=\tfrac12+\tfrac{\sqrt3}{2}v.
\]
Since $\operatorname{Re}(pq)=\cos(\pi/5)$, we have
\begin{equation}\label{eq:rotation}
                  p^2=q^3=(pq)^5=-1,\qquad p^4=1.
\end{equation}
The only invariant real line for $\Ad_q$ is $\R v$, and the half-turn $\Ad_p$ does not
preserve this line. By orthogonality their common action on $\mathfrak k$ is irreducible.

Choose a finite cover by open sets $V_\alpha$ whose closures lie in oriented orthonormal
trivializations. In each trivialization multiply constant logarithms of $p,q$ by a cutoff
equal to one on $\overline V_\alpha$ and supported inside that trivialization. Exponentiating
gives global sections $p_\alpha,q_\alpha$. Let $A$ be the list of these sections. For the
trivial bundle we may use the single chart $B$ and constants $p,q$.

For a continuous real function $s$ supported in $V_\alpha$, define
\[
              d_\alpha(s)=\exp(sv)p\exp(-sv)p^{-1}
\]
there, and extend by the identity. For $d=d_\alpha(s)$ set
\[
 R_2=(dp_\alpha)^2p_\alpha^{-2},\qquad
 R_5=(dp_\alpha q_\alpha)^5(p_\alpha q_\alpha)^{-5}.
\]
Both words are the identity. On the support of $s$ the element $\exp(sv)$ commutes with $q$,
so the powers cancel by \eqref{eq:rotation}. Elsewhere $d=1$. We use the single relation
\begin{equation}\label{eq:ratio}
                          R_5R_2^{-2}=1.
\end{equation}
It has exponent sum one on $d$ and zero on $A$. Killing $p_\alpha,q_\alpha$ reduces it to $d=1$.

\begin{lem}\label{lem:words}
Every section homotopic through unit sections to the identity is a finite product of
conjugates of sections $d_\alpha(s)$ by words in $A$.
\end{lem}
\begin{proof}
The derivative at zero of $d(s)=\exp(sv)p\exp(-sv)p^{-1}$ is $w=v-\Ad_pv\ne0$. Irreducibility
supplies three words $h_1,h_2,h_3$ in $p,q$ for which $\Ad_{h_i}w$ form a basis. Consequently
\[
 (s_1,s_2,s_3)\longmapsto\prod_{i=1}^3 h_i d(s_i)h_i^{-1}
\]
has a local inverse near $1$ taking $1$ to zero.

First consider $\exp f$. Take a partition of unity $\phi_\alpha$ with supports in $V_\alpha$.
For a common large integer $L$ each $\exp(\phi_\alpha f/L)$ lies in the inverse neighborhood
in its chart. The resulting three real parameter functions extend by zero, with supports in
$V_\alpha$. Substituting $p_\alpha,q_\alpha$ in the words now gives the required expression
for that factor everywhere. At each point the vectors $\phi_\alpha f$ are collinear, so the
product of the $L$th powers of the factors is $\exp f$.

Finally, subdivide a homotopy from the identity finely enough that successive quotients have
values in the domain of the logarithm about the identity in every fiber. This is possible by
compactness. The endpoint is a product of these exponential sections.
\end{proof}

\begin{lem}\label{lem:force}
Let $u_1,\ldots,u_k\in\mathcal S$ be nowhere simultaneously central. Every exponential
section is a finite product of terms
\[
                  h[u_i,b]h^{-1},\quad h\in A\cup\{1\},
\]
where each $b$ is an exponential section.
\end{lem}
\begin{proof}
At $x\in B$, with one variable $Y_{i,h}\in E_x$ per pair and a fixed order, put
\[
 F_x(Y)=\log\prod_{i,h}h(x)[u_i(x),\exp Y_{i,h}]h(x)^{-1}.
\]
This is defined near the zero section. Its derivative there is
\[
 D_x(Y)=\sum_{i,h}\Ad_{h(x)}(\Ad_{u_i(x)}-1)Y_{i,h}.
\]
Choose a noncentral $u_i(x)$. The image of $\Ad_{u_i(x)}-1$ is a plane. The plane and its
transforms by $p_\alpha(x),q_\alpha(x)$ for a chart containing $x$ span $E_x$, by
irreducibility. Thus $D_x$ is onto.

The continuous family $J_x=D_x^*(D_xD_x^*)^{-1}$ consists of right inverses. The maps
$F_xJ_x$ have derivative the identity at zero. Continuity of their fiber derivatives and
compactness give a common closed ball of radius $\delta>0$ on which these derivatives differ
from the identity by at most $1/2$ in operator norm. For a section $f$ of norm below
$\delta/2$, the iteration
\[
               y\longmapsto y-F_x(J_xy)+f(x)
\]
preserves the ball and contracts distances by at least a factor of two. Starting at zero
gives a uniform limit continuous in $x$. Taking $Y=J_xy$ at the limit yields the asserted
identity for $\exp f$. For an arbitrary $f$, apply this to $f/L$ for large $L$ and raise the
result to the $L$th power.
\end{proof}

\begin{lem}\label{lem:rf}
Every finitely generated subgroup of $\mathcal S$ is residually finite.
\end{lem}
\begin{proof}
A nonidentity section is nonidentity at some point. Evaluating there gives a finitely
generated subgroup of $\SU\subset\operatorname{GL}_2(\mathbb C)$. In the ring generated over
$\Z$ by the entries of generators and their inverses, invert a nonzero entry of the
difference of the chosen matrix from the identity. Reduction modulo a maximal ideal then
separates it from the identity in a finite group, since a field of finite type as a
$\Z$-algebra is finite.
\end{proof}

\section{A single group of weight one}

We apply Section~\ref{sec:relations} to the trivial bundle over $S$ of
Section~\ref{sec:tuples}. Use the single chart, so $A=\{p,q\}$. Lemma~\ref{lem:force} applied
to $U_*$ expresses the constant section $p$ as a finite product
\begin{equation}\label{eq:p}
         p=\prod_{\nu=1}^L h_\nu[(U_*)_{i_\nu},b_\nu]h_\nu^{-1},
        \qquad h_\nu\in\{1,p,q\}.
\end{equation}
The auxiliary functions $b_\nu$, as well as $a_i$ and $b$, are exponentials. The map $t$
factors through the circle and is null-homotopic in $K=S^3$. Apply Lemma~\ref{lem:words} to
this finite collection. This gives words for $a_i,b,t,b_\nu$ in $p,q$ and finitely many
symbols $d_1,\ldots,d_s$ representing the required variations. Fix those words once and for all.

Define $G_1$ on $p,q,d_1,\ldots,d_s$ by the relations below.
\begin{enumerate}
\item $p^2=q^3=(pq)^5$ and $p^4=1$,
\item relation \eqref{eq:ratio} for each $d_\mu$,
\item equation \eqref{eq:p} and $[t,p]=1$, using the fixed words.
\end{enumerate}
In the third item the last entry of $U_*$ is the literal commutator $[b,p]$. No
identification with $b^2$ is required in the abstract presentation. All relators hold as
functions, so there is a homomorphism $\rho:G_1\to C(S,K)$. Let $H_1=\rho(G_1)$.

\begin{prop}\label{prop:one}
The groups $G_1$ and $H_1$ are perfect of weight one. In each of them the tuples
\eqref{eq:tuple}, interpreted using the fixed words, normally generate and are pairwise
inequivalent. The group $H_1$ is residually finite.
\end{prop}
\begin{proof}
In the abelianization $2p=3q=5(p+q)$, so $19p=0$. Together with $4p=0$ this forces $p=0$, and
$3q=5q=0$ then gives $q=0$. Relation~\eqref{eq:ratio} kills each $d_\mu$ in the
abelianization. Thus $G_1$ and its image are perfect. In the quotient by the normal closure
of $p$ one has $q^3=q^5=1$, and then $d_\mu=1$ for every $\mu$. Both groups are nontrivial
because $p$ has a nonidentity function image.

For each $j$, kill the entries of $U_j$ in $G_1$. The relation $[t,p]=1$ gives the first
equality in \eqref{eq:comm} inside $G_1$, so the quotient kills $U_*$. Equation~\eqref{eq:p}
now kills $p$ and the quotient is trivial. This proves normal generation, also in the image
group. Propositions~\ref{prop:move} and \ref{prop:link} give distinct invariants $j$ in the
image, hence in $G_1$. Residual finiteness follows from Lemma~\ref{lem:rf}.
\end{proof}

\section{Prescribing the weight}

We include the auxiliary construction of groups of prescribed weight so that the argument is
independent of any existence theorem for groups of large normal rank.

\begin{lem}\label{lem:weight}
For every $r\geq2$ there is an epimorphism $P_r\to H_r$ of perfect groups of weight $r$ with
$P_r$ finitely presented and $H_r$ finitely generated and residually finite.
\end{lem}
\begin{proof}
Let $m=r-1$ and take $B=\RP^{2m}\times\RP^m$. Write $L,M$ for the tautological real lines
pulled back from the two factors. The bundle $E=L\oplus M\oplus(L\otimes M)$ is oriented by
the frame $(x,y,x\otimes y)$ for unit representatives $x,y$. Changing either sign changes two
vectors of the frame. With $a=w_1(L)$ and $b=w_1(M)$, the Whitney formula gives
\[
 w_{3m}(E^{\oplus m})=(ab(a+b))^m=a^{2m}b^m\ne 0
 \quad\text{in }\F_2[a,b]/(a^{2m+1},b^{m+1}).
\]
Thus every $m$ sections of $E$ have a common zero. In particular every $m$ sections of the
unit quaternion bundle take simultaneous central values somewhere, by considering their
imaginary parts.

On the other hand, in the indicated frame the $r$ triples
\[
 v_i=(x_i,y_i,x_{m+i}y_{m+1})\quad (1\leq i\leq m),\qquad
 v_r=(0,y_{m+1},0)
\]
transform as sections and have no common zero, since the middle coordinates together give the
entire unit vector $y$. For sufficiently small $\eps>0$ the sections $u_i=\exp(\eps v_i)$ are
nowhere simultaneously central.

Choose $A$ as in Section~\ref{sec:relations}. For each $a_0\in A$, apply
Lemma~\ref{lem:force} to express $a_0$ as a product of conjugates of commutators $[u_i,b]$.
Now apply Lemma~\ref{lem:words} to all the $u_i$ and all the auxiliary $b$ appearing in these
expressions. Only finitely many variations are used. Present $P_r$ on the symbols in $A$ and
these variations, with one relation \eqref{eq:ratio} for each variation and the commutator
identity just obtained for each $a_0$, substituting the words for $u_i$ and $b$. Denote its
image in $\mathcal S$ by $H_r$. All the relations hold by construction.

In the abelianization the commutator identities kill $A$, and \eqref{eq:ratio} kills the
variations. In the quotient killing the $r$ words $u_i$, exactly the same two lists of
relations force every generator to be trivial. This gives perfection and weight at most $r$
in both groups.

For any $m$ elements of $H_r$ evaluate at a point of simultaneous centrality and project to
$K/\{1,-1\}$. The resulting homomorphism kills those elements and is nontrivial, since in a
chart containing the point the section $p_\alpha$ takes the noncentral value $p$. Thus
$w(P_r)\geq w(H_r)>m$. Apply Lemma~\ref{lem:rf} to finish the proof.
\end{proof}

\begin{lem}\label{lem:product}
Suppose $A_1,A_2$ are perfect and $(x_i)_{i=1}^n,(y_i)_{i=1}^n$ normally generate them,
respectively. Then $((x_i,y_i))_{i=1}^n$ normally generates $A_1\times A_2$. In particular
the weight of the product of two finitely generated perfect groups is the maximum of their
weights.
\end{lem}
\begin{proof}
In the quotient killing the pairs, the images of $(x_i,1)$ and $(1,y_i)$ are inverses. Each
lies in both factor images and is therefore central, since those images commute and generate
the quotient. Each factor image is normally generated by central elements, hence abelian.
Perfection makes both images trivial. Padding shorter tuples by identities gives the upper
weight bound, and projection gives the lower bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For $r=1$ use Proposition~\ref{prop:one}. For $r\geq2$ take the epimorphism
\[
               G_1\times P_r\longrightarrow H_1\times H_r
\]
given by Proposition~\ref{prop:one} and Lemma~\ref{lem:weight}. The source is finitely
presented, since one can add finitely many commutation relations between the two finite sets
of generators. The target is residually finite by projection to the factors. Both products
have weight $r$ by Lemma~\ref{lem:product}.

Choose a fixed normally generating $n$-tuple of $P_r$, padding with identities if necessary,
and pair it entrywise with each $U_j$. The paired tuples normally generate by
Lemma~\ref{lem:product}. An equivalence in either product would project to one in $H_1$,
contradicting Proposition~\ref{prop:one}.
\end{proof}

\begin{cor}\label{cor:finite}
In every finite quotient of either group in Theorem~\ref{thm:main}, the images of all the
tuples belong to one Andrews--Curtis class.
\end{cor}
\begin{proof}
We give the argument for perfect groups, a special case of the finite-group theorem of
Borovik, Lubotzky and Myasnikov \cite{BLM}. Let $F$ be a nontrivial finite perfect group, and
let $(x_1,\ldots,x_n)$ normally generate it. For every maximal proper normal subgroup $M$,
the quotient $F/M$ is nonabelian simple. The intersection of the other maximal proper normal
subgroups maps onto $F/M$. Indeed, each of them maps onto it, and the iterated commutator of
these subgroups lies in their intersection and still maps onto $F/M$ by perfection. An empty
intersection means $F$.

If $x_1\in M$, choose $x_i$ outside $M$ and choose $g$ in the indicated intersection whose
image does not commute with that of $x_i$. Replace $x_1$ by $x_1[g,x_i]$. This is a sequence
of moves, since one can conjugate $x_i$, multiply the first entry, undo the conjugation and
multiply by $x_i^{-1}$. The first entry now avoids $M$ and has unchanged images in all the
other simple quotients in the list. Repeating gives a first entry normally generating $F$.

With this first entry fixed, any other entry can be multiplied by products of
conjugates of the first entry and their inverses. Thus we can put a fixed normal generator in the second slot
and then use it to clear all the remaining slots, including the first. This gives a common
representative. Every finite quotient in the statement is perfect, so the conclusion follows.
\end{proof}

\section{Substitution in a free group}

The classical Andrews--Curtis conjecture concerns normally generating $n$-tuples of the free
group $F_n$. The invariant above has a specific limitation in this setting.

\begin{prop}
Let $R=(R_1,\ldots,R_n)$ normally generate $F_n$. The corresponding word map $R:X\to X$
restricts to a self-map of $N$ preserving divisibility on $H_d(N)$.
\end{prop}
\begin{proof}
If $R(x)$ is central, the homomorphism $F_n\to K/\{1,-1\}$ induced by $x$ kills all the
$R_i$. Hence $x$ is central. Conversely a central input has central output, so $R^{-1}(Z)=Z$.

The exponent matrix $T$ is unimodular because the $R_i$ generate the abelianization. Thus $T$
modulo two permutes $Z$ under the word map. In translated exponential coordinates at a
central tuple the derivative is $T\otimes I_3$, since the central signs commute with all
infinitesimal variations. It is invertible with the same orientation sign at every puncture.
The map on $H_{d+1}(X,N)$ is consequently a permutation with a common sign. By naturality of
the boundary map the same description holds on the quotient in Lemma~\ref{lem:lattice}. This
preserves divisibility.
\end{proof}

In particular, evaluating two normally generating $n$-tuples of $F_n$ on the same family of
representations cannot separate them by $I_\rho$ whenever it is defined. The counterexamples
above concern GACC~1.

\end{document}